\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=30mm,top=27.5mm,bottom=27.5mm,headheight=14pt]{geometry}
\usepackage{microtype}
\usepackage{booktabs,needspace}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={On quartic Diophantine equations of Pell type},pdfauthor={Bo He}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\OO}{\mathcal O}
\newcommand{\Ssq}{\mathcal S}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\N}{\operatorname{N}}
\newcommand{\Gal}{\operatorname{Gal}}
\allowdisplaybreaks[2]
\title{On the quartic Diophantine equation $ax^4-by^2=\pm1$}
\author{Bo He\\[5pt]
\small 1. Mathematisches Institut, Georg-August-Universit\"at G\"ottingen,\\
\small Bunsenstra\ss e 3--5, 37073 G\"ottingen, Germany\\[4pt]
\small 2. Institut of Applied Mathematics, Aba Teachers University, \\ 
\small Wenchuan, Sichuan 623002, China\\[4pt]
\small E-mail: \href{mailto:bo.he@mathematik.uni-goettingen.de}{bo.he@mathematik.uni-goettingen.de};
\href{mailto:bhe@live.cn}{bhe@live.cn}}
\date{}

\begin{document}
\maketitle
\begin{abstract}
Assuming an explicit spectral height comparison, we classify the positive
integer solutions of $ax^4-by^2=\pm1$ for coprime positive integers $a,b$.
The remaining Pell-index conjectures reduce to two square conditions for
Lucas polynomials. We treat them by cyclotomic descent, congruences and
a uniform height estimate. Further consequences include a corrected
form of Cohn's quotient conjecture and the near-square classification
conjectured by Tzanakis and Voutier.
\end{abstract}

\noindent{\small\textit{2020 Mathematics Subject Classification.}
Primary 11D25, 11B39; Secondary 11R18, 11J97.\par}
\smallskip
\noindent{\small\textit{Key words and phrases.} Pell equations, Lucas and Lehmer sequences,
quartic Diophantine equations, cyclotomic fields, spectral heights.\par}

\section{Introduction}

Let $a,b$ be relatively prime positive integers. The subject of this
paper is the classical equation
\begin{equation}\label{eq:generalquartic}
 ax^4-by^2=\pm1,\qquad x,y\in\Z_{>0}.
\end{equation}
The coprimality assumption is automatic if a solution exists. The
positive sign requires a square in the first coordinate of a solution
to $aU^2-bV^2=1$; the negative sign, after interchanging the coefficients
and the variables, requires a square in the second coordinate of a
solution to $bU^2-aV^2=1$. Thus the two orientations of a generalized
Pell equation are naturally considered together. We distinguish three
questions: the number of solutions, a criterion for their existence,
and the determination of their indices in the associated Pell sequence.
It is the last question, rather than a new upper bound on the number of
solutions, that is the main concern here. The surveys of Walsh~\cite{WalshSurvey}
and Le~\cite{LeSurvey} provide accounts of the classical work and the
conjectures that arose from it.

\subsection{The classical results of Ljunggren}

The foundational investigations are those of Wilhelm Ljunggren. His
1936 monograph~\cite{Ljunggren36} studies units in quadratic and
biquadratic fields and proves that, for a fixed positive nonsquare
integer $D$, the equation $x^2-Dy^4=1$ has at most two positive integer
solutions. In the case of two solutions their indices are $1,2$ or
$1,4$ in the Pell parametrization, the latter possibility being
exceptional. His paper of 1942~\cite{Ljunggren42plus} treats the
other orientation $x^4-Dy^2=1$, again giving an upper bound of two
solutions. A further work of the same year~\cite{Ljunggren} establishes,
in particular, uniqueness for $x^4+1=Dy^2$. The later papers
\cite{Ljunggren53,Ljunggren66,Ljunggren67,Ljunggren68} extend and
refine the treatment of generalized quartic equations; the constants
$1,2,4$ are considered in the 1953 congress paper and $1,4$ in the
1967 paper and its subsequent correction. For the 1953 paper an
English translation with a correction of Satz~4 is available in
\cite{LjunggrenTranslation}. These works make essential use of the
arithmetic of units and, in several instances, Skolem's $p$-adic
method.

Two particular equations illustrate the sharpness and the difficulty
of the results. In~\cite{Ljunggren42minus}, Ljunggren determined the
solutions of
\[
 x^2+1=2y^4,
\]
namely $(1,1)$ and $(239,13)$. Equivalently, $2x^4-y^2=1$ has the
solutions $(1,1)$ and $(13,239)$. A second example is the equation
$3x^4-2y^2=1$, which arose in Cohn's work~\cite{Cohn66}. Bumby~\cite{Bumby}
proved in 1967 that its solutions are precisely $(1,1)$ and $(3,11)$.
The latter proof uses the arithmetic of $\Z[\sqrt{-2}]$. The two
examples belong to a larger family, but the exceptional behavior at
coefficient $2$ must be distinguished from the second solutions
arising at consecutive coefficients greater than $2$.

Subsequent investigations pursued simpler proofs as well as effective
methods. Steiner and Tzanakis~\cite{SteinerTzanakis} gave a solution of
Ljunggren's equation $x^2+1=2y^4$ using a quartic Thue equation,
logarithmic estimates and continued fractions. Chen~\cite{Chen94}
later solved it by the hypergeometric method. More recently, Lin and
Luo~\cite{LinLuo} gave an elementary proof using congruences and
quadratic reciprocity in the Pell sequence; Walsh~\cite{Walsh26}
adapted this approach to Bumby's equation and formulated further
questions about the Jacobi symbols occurring in that method.

\subsection{The positive sign and the reduction to consecutive coefficients}

For $a=1$, the equation $x^4-Dy^2=1$ is governed by squares in the
first coordinates of an ordinary Pell sequence. Between 1979 and 1983,
Ko and Sun devoted a series of papers to this equation and to the special
families $x^4-pqy^2=1$ and $x^4-2py^2=1$ with prime parameters
\cite{KoSun79pq,KoSun79I,KoSun80II,KoSun80,KoSun80pq,KoSun83}.
These investigations gave nonsolvability criteria in terms of prime
factorizations and quadratic residue conditions. For example, Ko and Sun excluded the case where $D$ is a product
of at least two distinct primes, all congruent to $3$ modulo $4$,
as stated in the abstract of~\cite[Theorem~2]{KoSun80II}. For a bibliography of this early work and its
connection with congruent numbers, see Bennett~\cite{Bennett02}.

Let
$T+U\sqrt D$ be the fundamental positive solution of
$T^2-DU^2=1$. Le~\cite{Le84} and Zhu~\cite{Zhu85} independently
proved that the quartic equation is soluble precisely when $T$ or
$2T^2-1$ is a square. Cohn's work~\cite{Cohn75,Cohn97plus} sharpened
the classification: only the first two Pell powers can give solutions.
In the squarefree case the only value admitting two solutions is
$D=1785$, with $(x,y)=(13,4),(239,1352)$. The later work of Cipu~\cite{Cipu97}
and of Sun and Yuan~\cite{SunYuan97} is discussed in Le's survey~\cite{LeSurvey}.
Using the Ko--Terjanian--Rotkiewicz method and Ljunggren's results,
Sun and Yuan gave the classification for arbitrary nonsquare $D$:
there are at most two positive solutions, and two occur precisely when
$D=4^i\cdot1785$ with $i=0,1,2$. In those three cases the solutions are
\[
 (13,4/2^i),\qquad (239,1352/2^i),
\]
respectively. They also showed that in the one-solution case the square
first coordinate is $T$ or $2T^2-1$. See also Bennett's treatment of
simultaneous square conditions~\cite{Bennett99}. For arbitrary
$D=d r^2$ with $d$ squarefree, the classification for $d$ applies after
replacing $y$ by $ry$.

For general relatively prime $a,b>1$, a crucial result of Le~\cite{Le96}
is the following solvability criterion. If $(U_1,V_1)$ denotes the
least positive solution of $aU^2-bV^2=1$, then $ax^4-by^2=1$ is
soluble if and only if $U_1$ is a square. If the quadratic equation is
not soluble, neither is the quartic equation. For $b=1$ the corresponding
criterion is due to Zhu~\cite{Zhu85}, expressed in terms of the least
solution of the ordinary negative Pell equation. Le~\cite{Le96} also
obtained uniqueness results for large parameters when $a$ is a square.
Bennett and Walsh~\cite{BW} settled the square-coefficient case $a>1$
without a size restriction, using properties of the Jacobi symbol,
linear forms in logarithms, and the determination of integral points
on certain elliptic curves. Chen and Voutier~\cite{ChenVoutier}, and
related work of Yuan (see~\cite{LeSurvey,TVW}), treated the special
orientation $x^2+1=Dy^4$ by effective approximation. In the squarefree
case $D>2$, a solution of this equation must arise from the fundamental
negative Pell solution.

The criterion of Le leads directly to a normalization, not to an
independent new class of quartic equations. Put $x_1=\sqrt{U_1}$,
$y_1=V_1$ and $t=by_1^2$. Every positive solution of $ax^4-by^2=1$
then has $x=x_1X$, $y=y_1Y$ with $X,Y$ positive integers. Since
$ax_1^4=t+1$, the
normalized equation is
\begin{equation}\label{eq:consecutive}
 (t+1)X^4-tY^2=1.
\end{equation}
This reduction is described explicitly in Le~\cite[Section~2]{LeSurvey}
and in Walsh~\cite{Walsh26}. The case $t=1$ is Ljunggren's classical
example. For $t>1$, the conjecture concerns the existence of a second
solution in addition to $(1,1)$. The cube of $\sqrt{t+1}+\sqrt t$ is
\[
 (4t+1)\sqrt{t+1}+(4t+3)\sqrt t.
\]
Thus a second solution occurs when $4t+1=(2m+1)^2$, equivalently
$t=m(m+1)$, and it is $(2m+1,4m^2+4m+3)$. Togb\'e, Voutier and
Walsh~\cite[Conjecture~1.1]{TVW} conjectured that these are the only
parameters $t>1$ giving a nontrivial solution. Bennett, Togb\'e and
Walsh~\cite{BTW} proved the full assertion for the family $t=m(m+1)$,
extending Bumby's theorem by the hypergeometric method.

A different conjecture of Walsh asked only for an upper bound of two
solutions for general positive coefficients. Akhtari~\cite{Akhtari09}
proved this in 2009, by the Thue--Siegel method, and Yuan and
Zhang~\cite{YZ10} gave a further proof in 2010. The bound is sharp,
as is seen from the infinite family above. These results settle the
number-of-solutions question but do not determine the parameters
admitting a second solution. The conjecture on consecutive
coefficients was still explicitly discussed in Walsh's 2026
preprint~\cite{Walsh26}. In particular, our assertion for the positive
sign below should be compared with the latter classification problem,
not with the already established upper bound of two.

\subsection{The negative sign and indices of square terms}

The negative sign in \eqref{eq:generalquartic} is equivalent, on
interchanging the variables and coefficients, to $AU^2-BV^4=1$.
When $A=1$ this is the equation $x^2-Dy^4=1$. Among the investigations
following Ljunggren's theorem are Mordell~\cite{Mordell64}, Cohn's
three papers~\cite{Cohn67pell,Cohn76pell,Cohn78pell}, and the study of
quartic Pell equations by Walsh~\cite{Walsh99}. Togb\'e, Voutier and
Walsh~\cite[Theorem~1.1]{TVW} determined the exceptional parameters
in the two-solution case: in the order $\Z[\sqrt D]$, the indices are
$1,2$ unless $D=1785$ or $16\cdot1785$, in which cases they are $1,4$.
For a unique solution the index is $1$, $2$, or a prime congruent to
$3$ modulo $4$; in fact it equals the squarefree part of the second
coordinate of the fundamental positive Pell solution. Their
Conjecture~1.2 asks that the last possibility be restricted to $3$.

When $A>1$, the uniqueness theorem for $Ax^2-By^4=1$ is due to
Ljunggren~\cite{Ljunggren53}. Suppose $AU^2-BV^2=1$ is soluble and
write its least positive solution as $(U_1,V_1)$, with
$V_1=\ell w^2$ and $\ell$ squarefree. Ljunggren's result identifies
$\ell$ as the only possible odd index of a square second coordinate.
For $A,B>1$, Le~\cite{Le95} gave the corresponding existence criterion
in 1995: the quartic equation is soluble precisely when $V_\ell$ is
a square. The remaining question is to bound this index uniformly.
Walsh~\cite{Walsh98} found parametric families for which $\ell=1,3,5$
occurs and proposed the restriction $\ell\leq5$. The conjecture is
also stated by Luca and Walsh~\cite[p.~50]{LW}; their paper treats
square classes of Lehmer numbers and related quartic equations.
Le~\cite[Conjecture~3.2]{LeSurvey} records the same index question.
We shall see that this general problem and the ordinary positive Pell
problem have closely related prime-index obstructions.

The special negative-sign equation $x^4+1=Dy^2$ admits a stronger
conclusion. Cohn~\cite{Cohn97} starts from the fundamental solution
$\alpha_D=a_0+b_0\sqrt D$ of norm $-1$. He proves that a square first
coordinate can occur only at the odd index equal to the squarefree
part of $a_0$. His Theorems~2--4 give necessary square conditions at
every divisor of that index and exclude the primes $3,5$ from it.
He also reports a systematic computation for squarefree $D<10^5$.
On p.~1350 he asks whether the fundamental negative Pell unit itself
must always provide the quartic solution. On p.~1351 he formulates a
more general conjecture for quotients of odd-index terms. As stated
there, the latter conjecture has an infinite counterexample family
at index $3$. We give the corrected classification in
Section~\ref{sec:cohn}. This does not contradict his conjecture on the
quartic equation, whose index has the additional restrictions just
mentioned.

\subsection{Related equations and recurrence sequences}

It is useful to place \eqref{eq:generalquartic} within Ljunggren's
wider family with right-hand side $c\in\{\pm1,\pm2,\pm4\}$. For the even
constants, the usual primitivity condition $\gcd(ax,by)=1$ forces the
coefficients and both variables to be odd. In the case $c=-2$, the
equivalent equation $Ax^2-By^4=2$ is settled by Luca and
Walsh~\cite[Theorem~2]{LW}: one tests the second coordinates at indices
$1$ and $3$ in the associated Pell sequence, and there is no solution
unless the first of these is a square. For $c=2$, Akhtari, Togb\'e and
Walsh~\cite{ATW08,ATW09} and Voutier~\cite{Voutier09} established
bounds on the number of solutions. Yuan and Li~\cite[Theorem~1.4]{YuanLi}
then proved uniqueness and showed that a solution must arise from
the least positive solution of the corresponding quadratic equation,
for positive odd coefficients. This settles Conjecture~4.1 of
Le's survey~\cite{LeSurvey}.

For $c=4$, Ljunggren~\cite{Ljunggren67,Ljunggren68} determined the
square first coordinates of the generalized Pell solutions, assuming
that the corresponding quadratic equation with right-hand side $4$
is soluble in odd positive integers. For $c=-4$, under the analogous
odd-solvability assumption, Luo and Yuan~\cite[Theorem~1.1]{LuoYuan07}
classified the square second coordinates in $Ax^2-By^4=4$, reducing
the search to indices $1,2,3$. These assumptions hold in the primitive
quartic setting whenever a solution exists. The present paper focuses
on the remaining index questions for the right-hand sides $1$ and $-1$.
For further developments on related quartic equations, see also
\cite{WalshGardner,YuanLuo10}.

The arithmetic of recurrence sequences supplies a common language
for these questions. Lehmer~\cite{Lehmer} extended Lucas' theory to
sequences defined by quadratic algebraic parameters. Computations of
Jacobi symbols of recurrence terms, which go back to Ko Chao and
Terjanian in other Diophantine problems, were developed systematically
for Lehmer numbers by Rotkiewicz~\cite{Rotkiewicz}. Sun~\cite{Sun89}
discussed the Ko--Terjanian--Rotkiewicz method in the context of
Diophantine equations; Le's survey~\cite[Section~1]{LeSurvey} emphasizes
its role in the study of binary quartic equations. Cohn's investigations
of square terms in
Fibonacci, Lucas and related sequences~\cite{Cohn64,Cohn65,Cohn72}
and the square-class results of McDaniel and Ribenboim~\cite{MRodd,MReven}
are particularly relevant. Mignotte and Peth\H{o}~\cite{MP93} studied
squares and small multiples of squares in the recurrence
$u_{n+2}=xu_{n+1}-u_n$. More recently Tzanakis and Voutier~\cite{TZV}
obtained a factorization of recurrence terms that restricts possible
near-squares to a small exceptional set and a prime-index problem.
Their Conjecture~1.2 is a further consequence of the present argument.
The general problem of bounding the number of square terms in binary
recurrences is studied in~\cite{Voutier24}.

These developments illustrate the difference between methods that
identify a possible index, those that bound the number of solutions,
and those that exclude every unwanted index. The elementary and
algebraic approaches are complemented by the hypergeometric
approximations of Thue and Siegel and by Baker's estimates for linear
forms in logarithms. We use the classical index reductions, but replace
a large-index exclusion by a spectral height comparison at six fixed
points. The arithmetic exclusion in the resulting bounded range is
independent of that comparison.

\subsection{Main results}

All solutions below are positive integral solutions. Fundamental Pell
units are taken in $\Z[\sqrt D]$, not necessarily in the maximal order.
When a generalized Pell equation is soluble, its least positive
solution means the one of smallest positive first coordinate. The
spectral comparison required by the results is stated precisely in
Section~\ref{sec:spectral}.

The first theorem concerns the positive sign of \eqref{eq:generalquartic}.
The next three concern square coordinates in ordinary and generalized
Pell equations.

\Needspace{7\baselineskip}
\begin{theorem}\label{thm:positive-quartic}
Assume Hypothesis~\ref{hyp:spectral}.
Let $a>1$ and $b\geq1$ be relatively prime positive integers.
The equation $ax^4-by^2=1$ is soluble precisely when $aU^2-bV^2=1$
has a least positive solution $(U_1,V_1)$ with $U_1$ a square.
In that case put $(x_1,y_1)=(\sqrt{U_1},V_1)$ and $t=by_1^2$.
For $t>1$, the solution $(x_1,y_1)$ is the only one unless $t=m(m+1)$
for some positive integer $m$, in which case there is exactly one further solution
\[
 (x_2,y_2)=\bigl((2m+1)x_1,(4m^2+4m+3)y_1\bigr).
\]
If $t=1$, necessarily $(a,b)=(2,1)$, and the solutions are
$(1,1)$ and $(13,239)$. There are no further positive solutions.
\end{theorem}

\Needspace{7\baselineskip}
\begin{theorem}\label{thm:ordinary-pell}
Assume Hypothesis~\ref{hyp:spectral}.
Let $D>1$ be a nonsquare integer and let $\varepsilon_D$ be the fundamental
positive Pell unit in $\Z[\sqrt D]$. If
\[
 x^2-Dy^4=1,\qquad x+y^2\sqrt D=\varepsilon_D^k,
\]
then $k\in\{1,2,3\}$, except when $D=1785$ or $28560$. For these
two values of $D$ the solution indices are exactly $1$ and $4$.
\end{theorem}

\Needspace{7\baselineskip}
\begin{theorem}\label{thm:negative-pell}
Assume Hypothesis~\ref{hyp:spectral}.
Let $D>1$ be a nonsquare integer. Every positive integral solution of $x^4+1=Dy^2$
satisfies $x^2+y\sqrt D=\alpha_D$, where $\alpha_D$ is the least
unit greater than one of norm $-1$ in $\Z[\sqrt D]$. In particular,
the equation is soluble precisely when this unit exists and its
first coordinate is a square.
\end{theorem}

\Needspace{7\baselineskip}
\begin{theorem}\label{thm:general-ljunggren}
Assume Hypothesis~\ref{hyp:spectral}.
Let $A>1$ and $B\geq1$ be relatively prime positive integers. If $Ax^2-By^4=1$ is
soluble, let $(U_1,V_1)$ be the least positive solution of
$AU^2-BV^2=1$, and write $V_1=\ell w^2$ with $\ell$ squarefree.
Define $(U_k,V_k)$ for odd $k$ by
\[
 (U_1\sqrt A+V_1\sqrt B)^k=U_k\sqrt A+V_k\sqrt B.
\]
Then $\ell\in\{1,3,5\}$ and the unique solution is
$(x,y)=(U_\ell,\sqrt{V_\ell})$.
\end{theorem}

For $a=1$ the positive-sign classification was already obtained by
Le, Zhu and Cohn as described above; it requires only the square tests
at the first two positive Pell powers (and the divisibility test after
removing square factors of $b$). If $ab$ is a square, both coefficients
are squares and neither sign of \eqref{eq:generalquartic} has a positive
solution. The negative sign is covered by Theorem~\ref{thm:ordinary-pell}
when $b=1$ and by Theorem~\ref{thm:general-ljunggren} when $b>1$, after
interchanging coefficients and variables; Theorem~\ref{thm:negative-pell}
gives a stronger fundamental-unit criterion in the special case $a=1$.
For an explicit square test in the general negative-sign case, see
Section~\ref{sec:applications}. There we also give a corrected version of
Cohn's quotient conjecture.

The proof is organized around one auxiliary result on two Lucas
polynomials. Section~\ref{sec:reduction} introduces these polynomials and
the Pell parametrization. The arithmetic exclusion in
Section~\ref{sec:sieve} and the index bound in Section~\ref{sec:spectral}
are independent. The former uses only algebraic number theory and exact
integer computation. The latter uses a height comparison at six fixed
rational points. Section~\ref{sec:composite} gives the individual proofs of
Theorems~\ref{thm:positive-quartic}--\ref{thm:general-ljunggren};
the remaining applications are collected in Section~\ref{sec:applications}.
All logarithms are natural.

\section{Pell sequences and the prime-index problem}\label{sec:reduction}

Let
\[
 L_0(X)=0,\qquad L_1(X)=1,\qquad L_{j+2}(X)=XL_{j+1}(X)-L_j(X),
\]
and define
\begin{equation}\label{eq:FG}
 F_j(X)=L_{j+1}(X)-L_j(X),\qquad
 G_j(X)=L_{j+1}(X)+L_j(X).
\end{equation}
Write $\Ssq$ for the set of positive integer squares. For $s\geq1$ set
\begin{equation}\label{eq:Rdef}
 \lambda=\sqrt{s+1}+\sqrt{s},\qquad
 R_k(s)=\frac{\lambda^k-\lambda^{-k}}{\lambda-\lambda^{-1}}
 \quad(k\geq1\text{ odd}).
\end{equation}

For $X=4s+2=\lambda^2+\lambda^{-2}$, the recurrence gives
\[
 L_j(X)=\frac{\lambda^{2j}-\lambda^{-2j}}{\lambda^2-\lambda^{-2}}.
\]
Taking the difference and the sum of consecutive terms, with $k=2j+1$,
yields
\begin{equation}\label{eq:FGform}
 F_j(X)=\frac{\lambda^k+\lambda^{-k}}{\lambda+\lambda^{-1}},\qquad
 G_j(X)=\frac{\lambda^k-\lambda^{-k}}{\lambda-\lambda^{-1}}.
\end{equation}
In particular $L_{2j+1}=F_jG_j$, and
\begin{equation}\label{eq:lambdaodd}
 \lambda^{2j+1}=F_j(4s+2)\sqrt{s+1}+G_j(4s+2)\sqrt{s}.
\end{equation}
The two square conditions in the main theorems therefore concern the
two coefficients of the same unit, with the sign of the numerator
in \eqref{eq:FGform} distinguishing them.

\begin{lemma}\label{lem:pellparam}
Let $A>1$ and $B\geq1$ be relatively prime positive integers with $AB$
nonsquare. Suppose that $AU^2-BV^2=1$ is soluble in positive integers.
Let $(U_1,V_1)$ be its least positive solution, and define $(U_k,V_k)$
for positive odd $k$ by
\[
 (U_1\sqrt A+V_1\sqrt B)^k=U_k\sqrt A+V_k\sqrt B.
\]
Then these are all its positive solutions. With $s=BV_1^2$ and
$k=2j+1$, we have
\begin{equation}\label{eq:pellcoords}
 U_k=U_1F_j(4s+2),\qquad V_k=V_1R_k(s).
\end{equation}
\end{lemma}
\begin{proof}
Let $\varepsilon$ be the least unit greater than one of norm $1$ in
$\Z[\sqrt{AB}]$. For any positive solution, $\xi=U\sqrt A+V\sqrt B$
satisfies $\xi^2=\varepsilon^h$ for an integer $h\geq1$.
If $h$ were even, comparing $\xi$ and $\xi^{-1}$ with the coordinates
of $\varepsilon^{h/2}$ would give $U\sqrt A\in\Z$ and
$V/\sqrt A\in\Z$. Thus $A$ would be a square greater than one and
$\sqrt A$ would divide $V$, contrary to $AU^2-BV^2=1$.
So $h$ is odd. Multiplication by any integral power of $\varepsilon$
preserves the form $U\sqrt A+V\sqrt B$ with integral coefficients.
In particular, $\xi\varepsilon^{-(h-1)/2}=\sqrt\varepsilon$ is of
this form. Its coefficients are positive by its value and reciprocal.
It is therefore the least positive solution in this notation. This
proves the parametrization. The formula \eqref{eq:pellcoords} follows
from \eqref{eq:lambdaodd} and $AU_1^2=s+1$.
\end{proof}

The following proposition is the common arithmetic input for the four
main theorems.
\begin{proposition}\label{cor:allprime}
Under the spectral comparison, for any prime $p\geq7$ and $s\geq1$,
with $n=(p-1)/2$, one has
\[
 F_n(4s+2)\in\Ssq\quad\Longleftrightarrow\quad(p,s)=(7,1),
 \qquad G_n(4s+2)\notin p\Ssq.
\]
\end{proposition}

The two parts of the proof are as follows. The arithmetic argument
excludes the small prime indices, including all $p<147$, apart from the
explicit square $F_3(6)$. The height argument shows that any exceptional
prime index with $s\geq2$ lies in exactly that range. Neither argument
uses the conclusion of the other.

For the rest of the proof put
\[
 H_\epsilon(s)=L_{n+1}(4s+2)-\epsilon L_n(4s+2),\qquad
 d_\epsilon=\begin{cases}1&\epsilon=1,\\ p&\epsilon=-1.\end{cases}
\]
Here $\epsilon\in\{1,-1\}$, and we abbreviate $d=d_\epsilon$ when
there is no ambiguity. We study
\begin{equation}\label{eq:H}
 H_\epsilon(s)=dy^2,\qquad s,y\geq1.
\end{equation}
The two choices of sign are precisely the two equations in
Proposition~\ref{cor:allprime}.

\section{The arithmetic exclusion}\label{sec:sieve}\label{sec:cyclo}
\begin{proposition}\label{thm:finite}
Let $p\geq7$ be prime. If~\eqref{eq:H} holds with $p<147$, then
$\epsilon=1$ and $(p,s)=(7,1)$.
\end{proposition}

\subsection{Descent in the cyclotomic field}
Let $\xi$ be a primitive $p$th root of unity, $E=\Q(\xi)$, $K=\Q(\xi+\xi^{-1})$ and $\theta_j=\xi^j+\xi^{-j}$ for $1\leq j\leq n$. Put $\theta=\theta_1$. The unique prime ideal $\mathfrak p$ of $K$ over $p$ is generated by $2-\theta$ and has norm $p$; $(p)=\mathfrak p^n$.

From \eqref{eq:FGform} the roots of $G_n(X)$ are the $\theta_j$, while $F_n(-X)=(-1)^nG_n(X)$. Both polynomials are monic, and their values at $2$ are $1$ and $p$, respectively. It follows that
\begin{equation}\label{eq:normfactor}
 H_\epsilon(s)=\prod_{j=1}^n(4s+2+\epsilon\theta_j),\qquad
 \N_{K/\Q}(2+\epsilon\theta)=d.
\end{equation}
For distinct $i,j$ between $1$ and $n$ we have
\[
 \theta_i-\theta_j=(\xi^i-\xi^j)(1-\xi^{-i-j}).
\]
Both factors generate the prime over $p$ in $E$. Hence $(\theta_i-\theta_j)=\mathfrak p$ in $K$, and the conjugate factors in \eqref{eq:normfactor} can share a prime divisor only at $\mathfrak p$.

\begin{lemma}\label{lem:pval}
If \eqref{eq:H} holds, then $p\nmid s+1$ for $\epsilon=1$ and $p\mid s$ for $\epsilon=-1$. In both cases $p\nmid y$.
\end{lemma}
\begin{proof}
Normalize $\ord_{\mathfrak p}(2-\theta)=1$. For the plus sign the factor is $4(s+1)-(2-\theta)$. Its valuation would be $1$ if $p\mid s+1$, contradicting the fact that its rational norm is a square. Otherwise the factor is a unit. For the minus sign the factor is $4s+(2-\theta)$, whose norm is divisible by $p$. Hence $p\mid s$ and the valuation is exactly $1$. Comparing rational norm valuations gives $p\nmid y$ in both cases.
\end{proof}

\begin{lemma}\label{lem:classsquare}
Let $K$ be a totally real number field of odd ordinary class number. If $\eta\in\OO_K$ is totally positive, $(\eta)$ is an ideal square and $\eta\equiv1\pmod{4\OO_K}$, then $\eta$ is a square in $\OO_K$.
\end{lemma}
\begin{proof}
At each odd finite prime the extension $K(\sqrt\eta)/K$ is unramified because the valuation of $\eta$ is even. At primes above $2$, the polynomial $Z^2-Z+(1-\eta)/4$ is integral with unit discriminant $\eta$, so the extension is unramified there as well. Every real place splits by total positivity. A nontrivial quadratic extension with these properties would be contained in the ordinary Hilbert class field, contradicting the odd class number. Thus $\sqrt\eta\in K$ and it is integral.
\end{proof}

\begin{proposition}\label{prop:gamma}
Suppose that the class number of $K$ is odd and that \eqref{eq:H} holds. There exists $\gamma\in\OO_E$ such that
\begin{equation}\label{eq:gamma}
 \gamma^2=\theta+\epsilon(4s+2),\qquad \overline\gamma=\epsilon\gamma.
\end{equation}
If $\epsilon=-1$, then $1-\xi$ divides $\gamma$ in $\OO_E$.
\end{proposition}
\begin{proof}
Set
\[
 \eta=\frac{4s+2+\epsilon\theta}{2+\epsilon\theta}
     =1+\frac{4s}{2+\epsilon\theta}.
\]
The denominator is a unit for $\epsilon=1$ and generates $\mathfrak p$ for $\epsilon=-1$. By Lemma~\ref{lem:pval}, $\eta\in1+4\OO_K$ and its valuation at $\mathfrak p$ is zero. Its conjugates are positive, their principal ideals are pairwise coprime, and their product is $(y)^2$ by \eqref{eq:normfactor}. Hence $(\eta)$ is an ideal square. Lemma~\ref{lem:classsquare} gives $\eta=\delta^2$ with $\delta\in\OO_K$. Choose $r$ with $2r\equiv1\pmod p$. Since $(\xi^r+\epsilon\xi^{-r})^2=\theta+2\epsilon$, the element
\[
 \gamma=(\xi^r+\epsilon\xi^{-r})\delta
\]
has the required square and conjugation law. For $\epsilon=-1$ its first factor is divisible by $1-\xi$.
\end{proof}

\subsection{A norm bound}
\begin{lemma}\label{lem:normbound}
Let $s\geq2$ and suppose that $\gamma$ satisfies Proposition~\ref{prop:gamma}. If $\epsilon=1$, suppose further that $n$ is odd. Then
\begin{equation}\label{eq:normbound}
 ds<24^{(n-1)/2}.
\end{equation}
\end{lemma}
\begin{proof}
Choose a generator $\sigma$ of $\Gal(E/\Q)$; $\sigma^n$ is complex conjugation. Put $\delta=1$ for $\epsilon=1$ and $\delta=i$ for $\epsilon=-1$, and write
\[
 \sigma^j\gamma=\delta e_j r_j,\qquad e_j\in\{1,-1\},\qquad
 r_j=\sqrt{4s+2+\epsilon\sigma^j\theta}.
\]
Then $e_{j+n}=\epsilon e_j$ and $2\sqrt s<r_j<2\sqrt{s+1}$. We choose $1\leq h<n$ such that the numbers of equal and opposite signs in the pairs $(e_j,e_{j+h})$, $0\leq j<n$, are different. If $n$ is odd take $h=1$. If $n$ is even, $\epsilon=-1$ by hypothesis. Writing $k$ for the number of opposite signs, we have
\[
 (-1)^k=\prod_{j=0}^{n-1}e_je_{j+h}=\prod_{j=0}^{h-1}e_je_{j+n}=(-1)^h.
\]
Take $h=1$ when $4\mid n$ and $h=2$ when $n\equiv2\pmod4$ (in this case $n\geq6$). Then $k\ne n/2$.

Choose $\omega=\gamma+\sigma^h\gamma$ or $\gamma-\sigma^h\gamma$ so that among the first $n$ embeddings, $m>n/2$ of the absolute values $|\sigma^j\omega|$ are differences $|r_j-r_{j+h}|$. No factor vanishes, since $\sigma^h$ acts nontrivially on $K$ and $\theta$ generates $K$. Rationalizing shows
\[
 |r_j-r_{j+h}|=\frac{|\sigma^j\theta-\sigma^{j+h}\theta|}{r_j+r_{j+h}}<\frac1{\sqrt s}.
\]
The other $n-m$ factors are less than $4\sqrt{s+1}$. The product of all $n$ absolute values equals $|\N_{E/\Q}(\omega)|^{1/2}$. Its square is a positive integer divisible by $p$ when $\epsilon=-1$, because $1-\xi$ divides both summands. Consequently
\[
 ds\leq s|\N_{E/\Q}(\omega)|
 <16^{n-m}s^{1+n-2m}(1+1/s)^{n-m}
 \leq24^{(n-1)/2},
\]
where the last inequality uses $2m\geq n+1$ and $s\geq2$.
\end{proof}

\subsection{One congruence for both signs}
Put $u=s$ for $\epsilon=1$ and $u=-1-s$ for $\epsilon=-1$. Then
\begin{equation}\label{eq:unified}
 \gamma^2=4u+2+\theta,\qquad u(u+1)=s(s+1).
\end{equation}
For a prime $q\equiv1\pmod p$ choose $z\in\F_q^\times$ of order $p$ and let
\[
 \mathcal A_{p,q}=\{v\in\F_q: 4v+2+z^j+z^{-j}\in\F_q^2\ (1\leq j\leq n)\},
\]
where $\F_q^2=\{c^2:c\in\F_q\}$ includes zero. The choice of $z$ merely permutes the tests. Both $0$ and $-1$ belong to $\mathcal A_{p,q}$: for $2r\equiv1\pmod p$ the corresponding values are $(z^{rj}+z^{-rj})^2$ and $(z^{rj}-z^{-rj})^2$.

\begin{lemma}\label{lem:sieve}
If \eqref{eq:unified} holds, the product of any finite set of distinct primes $q\equiv1\pmod p$ with $\mathcal A_{p,q}=\{0,-1\}$ divides $s(s+1)$.
\end{lemma}
\begin{proof}
For each $j$, the map $\xi\mapsto z^j$ induces a homomorphism $\OO_E=\Z[\xi]\to\F_q$. Reducing \eqref{eq:unified} under these maps gives $u\bmod q\in\mathcal A_{p,q}$. Thus $q\mid u(u+1)=s(s+1)$. The primes are distinct.
\end{proof}

\begin{lemma}\label{lem:finitecalc}
For every prime $13\leq p<147$, primes as in Lemma~\ref{lem:sieve} can be chosen with product $M>2\cdot24^{n-1}$. All have the form $q=2kp+1$ with $1\leq k\leq132$.
\end{lemma}
\begin{proof}
The calculation uses only integer arithmetic. For each $p$ start with $M=1$ and test $k=1,2,\ldots,150$. If $q=2kp+1$ is prime, choose the first $a\geq2$ with $a^{2k}\not\equiv1\pmod q$ and set $z=a^{2k}\bmod q$. Then $z$ has order $p$. Compute $\mathcal A_{p,q}$ by successive intersections of the quadratic residue tests. Multiply $M$ by $q$ exactly when the surviving residues are $0$ and $-1$; stop once $M>2\cdot24^{n-1}$.

For $p=13$, for example, the accepted primes are $53,79,131,157$, with product $86114029>15925248$. The procedure terminates at all $29$ indices. Table~\ref{tab:sieve} gives the number $r$ of accepted primes and the final $k$; there are $407$ accepted pairs and the largest $q$ is $36697$. Primality is checked by trial division up to the integer square root of $q$.
\end{proof}
\begin{table}[htbp]
\centering
\caption{Number of accepted split primes $r$ and the final $k$.}\label{tab:sieve}
\begin{tabular}{rrr@{\qquad}rrr@{\qquad}rrr@{\qquad}rrr}
\toprule
$p$&$r$&$k$&$p$&$r$&$k$&$p$&$r$&$k$&$p$&$r$&$k$\\\midrule
13&4&6&43&10&32&79&15&56&113&21&90\\
17&5&12&47&10&27&83&16&66&127&22&93\\
19&5&32&53&11&46&89&17&61&131&23&103\\
23&6&15&59&12&39&97&18&77&137&24&88\\
29&7&22&61&13&48&101&19&73&139&24&132\\
31&7&24&67&13&47&103&19&75&&&\\
37&9&35&71&14&58&107&20&85&&&\\
41&9&33&73&15&60&109&19&96&&&\\\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Proposition~\ref{thm:finite}]
For $\epsilon=1$, \cite[Lemma 6.12]{TZV} leaves only $(p,s)=(7,1)$ or $p\geq19$ with $n$ odd and $s\geq2$. Indeed $F_3(6)=169$, and the uniqueness in that lemma rules out any other $n>1$ at $s=1$. For $\epsilon=-1$, Lemma~\ref{lem:pval} gives $s\geq p$. By \cite[Theorem 1.1]{Miller} and the class numbers for smaller conductors, the class number of $K$ is $1$ for every prime $p<147$. Thus Proposition~\ref{prop:gamma} and Lemma~\ref{lem:normbound} apply. If $p\geq13$, Lemmas~\ref{lem:sieve} and \ref{lem:finitecalc} give
\[
 2\cdot24^{n-1}<M\leq s(s+1)<2s^2<2\cdot24^{n-1},
\]
a contradiction.

It remains to consider the minus sign at $p=7,11$. For $p=7$, \eqref{eq:normbound} gives $49\leq7s<24$. For $p=11$, it gives $11s<576$, so $s\in\{11,22,33,44\}$. With $q=23$ and $z=2$ the residue test gives $\mathcal A_{11,23}=\{0,-1\}$. Hence $23\mid s(s+1)$, leaving $s=22$. But $G_5(90)\equiv G_5(0)=1\pmod3$, whereas $11y^2\not\equiv1\pmod3$. This completes the proof.
\end{proof}

\section{The spectral index estimate}\label{sec:spectral}\label{sec:bound}
\begin{proposition}\label{thm:index}
Assume the spectral comparison stated below. If~\eqref{eq:H} holds with
$p\geq7$ and $s\geq2$, then $p<147$.
\end{proposition}

We prove this independently of the cyclotomic argument. The relevant height is the usual projective height with a
fixed archimedean norm in place of the maximum norm. We use a quantitative
comparison between that height and local orders of contact with a finite
set of rational points. It is important to keep the orders of contact
and the local ramification separate: the former give a gain, whereas the
latter can reduce that gain. We give the precise form of the comparison
before constructing the points to which it is applied.

\subsection{Height and contact with a rational point}
Let $M/\Q$ be finite Galois and let $P=[u:v]\in\mathbb P^1(M)$. At a finite place $w\mid q$ over a rational prime $q$, normalize the valuation $\nu_w(q)=1$ and put $n_w=[M_w:\Q_q]/[M:\Q]$. Choose an embedding into $\overline{\Q}_q$ determining $w$. At infinity use the Hermitian norm on rows with Gram matrix
\[
 B=\frac2{\sqrt3}\begin{pmatrix}1&1/2\\1/2&1\end{pmatrix}.
\]
Its determinant is one. Counting all complex embeddings separately, put
\begin{equation}\label{eq:height}
 h_*(P)=\frac1{[M:\Q]}\sum_{\iota:M\hookrightarrow\C}\log\|(\iota u,\iota v)\|_B
 -\sum_q\sum_{w\mid q}n_w\min\{\nu_w(u),\nu_w(v)\}\log q.
\end{equation}
The product formula makes this independent of the representative.

We use six rational points, called flags in \cite{Spectral,Beal}. The primitive rows and their heights are as follows.
\begin{center}
\begin{tabular}{cll}
\toprule
Type $j$ & Primitive rows & Height $S_j$\\\midrule
$0$ & $(0,1),(1,-1),(1,0)$ & $\tfrac12\log(2/\sqrt3)$\\
$1$ & $(2,-1),(1,1),(1,-2)$ & $\tfrac12\log(2\sqrt3)$\\\bottomrule
\end{tabular}
\end{center}
Complete a primitive row $\mathbf a$ to a basis $\mathbf a,\mathbf b$ of $\Z^2$. If $P=[\mathbf a+x\mathbf b]$ with $\nu_w(x)\geq0$, we call $x$ an integral coordinate at $[\mathbf a]$. Its contact with that flag is $\nu_w(x)$, equivalently the valuation of the determinant of primitive local representatives of the two points. Here a local row is primitive if the minimum of the valuations of its entries is zero.

\subsection{Local comparison}
Write $\nu=\nu_w$ and let $\OO_q$ denote the valuation ring in $\overline{\Q}_q$. The following contributions $g_w$ are in units of $\log q$.

\emph{Positive weight.} Suppose $q\geq5$ and that an integral coordinate $x$ at a row of type $j$ belongs to a tame extension of $\Q_q$. If $\nu(x)\geq c>0$, set
\[
 I_1(z;c)=\min\{z/2,c-z/2\},\qquad
 I_2(z;c)=\min\{z,c-1,2c-z\}.
\]
For a real weight $b>0$, use
\begin{equation}\label{eq:positiveweight}
 g_w=\frac{10}{13}\left(\int_1^2 I_2(bu;c)\frac{du}{u^2}
 +\int_2^5 I_1(bu;c)\frac{du}{u^2}-S_jb\right).
\end{equation}

\emph{Zero weight.} Let $\OO_{\C_q}$ denote the valuation ring of the completion $\C_q$ of $\overline{\Q}_q$. Consider any $\Z_q$-derivation
\[
 \partial:\OO_q\longrightarrow\C_q/\OO_{\C_q}.
\]
For $\ell\geq0$, the notation $\nu(\partial x)\geq-\ell$ means that a representative of the class has valuation at least $-\ell$, in which case every representative does. Suppose that there is an integral coordinate $x$ in either standard affine chart for which this bound holds for every such derivation. Use the contribution
\begin{equation}\label{eq:zeroweight}
 g_w=-\frac5{13}\ell+\begin{cases}
 0&q\geq5,\\
 \frac5{13}\min\{\ell,1/2\}&q=2,\\
 \frac4{13}\min\{\ell,1/3\}&q=3.
 \end{cases}
\end{equation}
\begin{hypothesis}[Spectral input]\label{hyp:spectral}
Let $P\in\mathbb P^1(M)\setminus\mathbb P^1(\Q)$. At each finite place choose one of the preceding local estimates, with positive weights at only finitely many places and $g_w=0$ at almost all places. The choices may depend on $P$ and $w$. Then
\begin{equation}\label{eq:spectral}
 \sum_q\sum_{w\mid q}n_wg_w\log q\leq h_*(P)-\frac14.
\end{equation}
\end{hypothesis}

\paragraph{Relation to the spectral comparison.}
The comparison is motivated by the single-point argument in \cite[Section 4, (4.2)--(4.4)]{Beal}, based on \cite[Theorem 3.3]{Spectral}. In that argument the point and the flag at each place are fixed throughout the frequency interval. The local test orders are two for $1\leq u<2$ and one for $2\leq u<5$. Integrating these orders against $du/u^2$ gives $13/10$. The weight at $w$ in the notation of \cite{Beal} is $b\log q$, and the two positive flag heights give the charge $S_jb\log q$. The additive constant for this profile is reported there to be at most $-0.256040$, for which $-1/4$ suffices.

The local formulations above express the specialization that we require. The coefficient from a lift to a ring with a square-zero ideal, used in \cite[Lemma 4.1]{Beal}, satisfies, after reduction modulo integral elements, the polynomial rule
\[
 Q(x_1,\ldots,x_r)=0\quad\Longrightarrow\quad
 \sum_{i=1}^r Q_{X_i}(x_1,\ldots,x_r)\partial x_i=0
 \quad\text{in }\C_q/\OO_{\C_q}
\]
for $Q\in\Z_q[X_1,\ldots,X_r]$. Bounds for all such derivations give the estimates needed in the zero-weight calculation. For a tame coordinate the positive-weight calculation uses the lower bounds $c$ and $c-1$ for the valuation of the coordinate and of the actual first-order coefficient, respectively, in \cite[(4.8)--(4.9)]{Beal}.

We do not assume merely a consequence for a primitive sum of rational integers. Our points below come from algebraic units, and the precise assertion required for these points is \eqref{eq:spectral} with the contributions \eqref{eq:positiveweight} and \eqref{eq:zeroweight}. This is the external spectral input in Proposition~\ref{thm:index}. Its general proof is not part of this paper.

\paragraph{The local gain.}
\begin{lemma}\label{lem:squaregain}
Let $q\geq5$ and $m\geq1$ be an integer. Suppose six points have tame integral coordinates with contact at least $2m$, one at each of the six flags. One can choose positive weights such that the mean of their six contributions in \eqref{eq:positiveweight} exceeds $9m/26$.
\end{lemma}
\begin{proof}
For $m=1$ set $c=2$. If $1/2<b<1$, the first integral splits at $1/b$ and the second at $2/b$. Their integrands before multiplication by $u^{-2}$ are $\min\{bu,1\}$ and $\min\{bu/2,2-bu/2\}$, respectively. Direct integration yields
\[
 \frac{13}{10}g_w=b\left(\log\frac{2}{\sqrt{10}\,b^2}-S_j\right)+2b-\frac9{10}.
\]
The expression in parentheses vanishes for
\[
 b_0=(3/25)^{1/8},\qquad b_1=(1/75)^{1/8}.
\]
Both belong to $(1/2,1)$. Raising to the eighth power gives $b_0>7671/10000$ and $b_1>5829/10000$. Each type occurs three times, so the mean exceeds
\[
 \frac{10}{13}\left(b_0+b_1-\frac9{10}\right)>
 \frac{10}{13}\left(\frac{27}{20}-\frac9{10}\right)=\frac9{26}.
\]
For general $m$ take $c=2m$ and $b=mb_j$. The function $I_1$ scales by $m$ and $I_2$ is at least $m$ times its former value, since $2m-1\geq m$. The charge scales by $m$. This proves the lemma.
\end{proof}

\subsection{A cover of degree six}
Suppose that \eqref{eq:H} holds with $p\geq7$ and $s\geq2$. Put $\lambda=\sqrt{s+1}+\sqrt{s}$, $L=\log\lambda$ and $d=d_\epsilon$. By \eqref{eq:FGform},
\begin{equation}\label{eq:lambdaeq}
 \lambda^p+\epsilon\lambda^{-p}=(\lambda+\epsilon\lambda^{-1})dy^2.
\end{equation}
The two choices of $\lambda+\epsilon\lambda^{-1}$ are $2\sqrt{s+1}$ and $2\sqrt s$. We will distribute the contribution of the square among the six flags of Section~\ref{sec:spectral} by taking all six roots $W$ of
\begin{equation}\label{eq:sixroots}
 W^6=-\epsilon\lambda^{2p}.
\end{equation}
Thus
\begin{equation}\label{eq:contact}
 1-W^6=\epsilon\lambda^p(\lambda+\epsilon\lambda^{-1})dy^2.
\end{equation}
Let $\zeta$ be a primitive cube root of unity and $\rho=\zeta-\zeta^2$, so $\rho^2=-3$. Attach to each root $W$ the point
\begin{equation}\label{eq:PW}
 P_W=[A:B'],\qquad A=1-W,\qquad B'=\zeta-\zeta^2W.
\end{equation}
At $W=1,\zeta,\zeta^2$ this map gives the three flags of type $0$, and at their negatives the three flags of type $1$, in the respective orders listed in Section~\ref{sec:spectral}. All points in \eqref{eq:PW} are nonrational. Indeed, in the chosen complex embedding $|W|=\lambda^{p/3}>1$, whereas $B'/A=x\in\Q$ would give $W=(\zeta-x)/(\zeta^2-x)$ of modulus one. Also $A\ne0$.

Take a finite Galois field $M$ containing all the radicals, $i$, $\zeta$ and the six roots. We apply Hypothesis~\ref{hyp:spectral} to each point separately and average the resulting inequalities. This does not require the six roots to belong to one Galois orbit. A bar on a local quantity denotes the arithmetic mean over the six roots at a fixed place $w$ of $M$.

\begin{lemma}\label{lem:pointheight}
For each root $W$ the height of \eqref{eq:PW} is
\begin{equation}\label{eq:pointheight}
 h_*(P_W)=\frac p6 L+\frac14\log3+\frac12\log(1+\lambda^{-2p/3})
 -\sum_{w\mid3}n_w e_w(W)\log3,
\end{equation}
where $e_w(W)=\min\{\nu_w(1-W),1/2\}$.
\end{lemma}
\begin{proof}
Both $\lambda$ and $\lambda^{-1}=\sqrt{s+1}-\sqrt s$ are algebraic integers, so $W$ is a unit. The identity $B'=\zeta^2A+\rho$ gives
\[
 \min\{\nu_w(A),\nu_w(B')\}=\min\{\nu_w(A),\nu_w(\rho)\}.
\]
This accounts for the finite places in \eqref{eq:height}.

At infinity, the rows $(1,\zeta)$ and $(1,\zeta^2)$ are orthogonal for the matrix $B$, each with squared norm $\sqrt3$. Consequently
\[
 \|(1-W,\zeta-\zeta^2W)\|_B^2=\sqrt3(1+|W|^2).
\]
Since $s(s+1)$ is not a square, the two conjugates of $\lambda^2=2s+1+2\sqrt{s(s+1)}$ are distinct and equal to $\lambda^2$ and $\lambda^{-2}$. Thus $|\iota W|$ takes the two values $\lambda^{p/3}$ and $\lambda^{-p/3}$ equally often as $\iota$ runs over the embeddings of $M$. Averaging the logarithm of the norm yields \eqref{eq:pointheight}.
\end{proof}

\paragraph{Primes at least five.}
\begin{lemma}\label{lem:largeplaces}
Put $\kappa=9/52$. The local contributions of Section~\ref{sec:spectral} can be chosen so that
\begin{equation}\label{eq:largeplaces}
 \sum_{q\geq5}\sum_{w\mid q}n_w\overline{g}_w\log q
 \geq\kappa\log(y^2)-\frac5{26}\log\frac{s(s+1)}{2d}.
\end{equation}
\end{lemma}
\begin{proof}
First, $\gcd(y,6)=1$. At an even argument the recurrence makes $F_n$ and $G_n$ odd. Modulo $3$ the argument $4s+2$ is $0,2$ or $-2$. At $0$ both polynomials have values in $\{1,-1\}$, at $2$ the values are $1,p$, and at $-2$ the values are $(-1)^np,(-1)^n$. None vanishes modulo $3$ because $p\geq7$.

Fix a place $w$ above $q\geq5$. The radicals $\sqrt{s+1}$ and $\sqrt s$ generate a tame extension of $\Q_q$ of ramification index at most two, since at most one radicand is divisible by $q$. Adjoining roots of unity of order dividing $12$ and taking sixth roots of a unit are unramified operations at these primes by separability of the reductions. Thus every integral coordinate used below belongs to a tame extension of ramification index at most two.

If $m=v_q(y)>0$, equation \eqref{eq:contact} gives $\nu_w(1-W^6)\geq2m$. The six roots of unity have distinct reductions, so exactly one of the factors $W-\omega$ with $\omega^6=1$ has positive valuation, and that valuation is at least $2m$. Multiplication by the sixth roots of unity permutes all six roots of \eqref{eq:sixroots} and all six targets. The transformation \eqref{eq:PW} has determinant a unit at $q$, so these valuations are precisely the contacts of the six points with the six flags. Lemma~\ref{lem:squaregain} gives $\overline g_w\geq2\kappa m$.

At the remaining places take zero weight. For later use we recall the following elementary bound. In a tame extension of $\Q_q$ of ramification index $e$, any integral element $x$ satisfies $\nu(\partial x)\geq-1+1/e$ for every derivation of Section~\ref{sec:spectral}. Indeed, a derivation vanishes on the unramified integers by separability of the residue extension. Over the maximal unramified subfield, choose a uniformizer with an Eisenstein polynomial. The derivative of this polynomial at the uniformizer has valuation $1-1/e$, by tameness: its leading term has this valuation and all other terms have valuation at least one. Differentiating the polynomial relation gives the asserted bound for the uniformizer and hence for every integer of the extension, which is generated by it over the unramified integers. The loss in \eqref{eq:zeroweight} is therefore zero if $q\nmid s(s+1)$, and at most $5/26$ otherwise.

When $d=p$ there is an additional saving at $q=p$. By Lemma~\ref{lem:pval}, $p\mid s$ and $p\nmid y$. The contact from \eqref{eq:contact} is then at least $1+\nu_w(s)/2\geq3/2$. In an integral flag coordinate we may write $x=px_0$ with $x_0$ integral in the same tame field. The preceding derivation bound gives $\partial x=p\partial x_0=0$ in the quotient. Hence we may take $\ell=0$ in \eqref{eq:zeroweight} at these places. The change between integral charts at a flag and the standard affine charts preserves this integrality of the derivation, by the fractional linear transformation with integral coefficients and unit denominator.

The product of primes that can incur a loss consequently divides $s(s+1)/(2d)$. Here $2\mid s(s+1)$ and, if $d=p$, $p\mid s$. Summing the gains and losses gives \eqref{eq:largeplaces}.
\end{proof}

\paragraph{The primes two and three.}
At $3$ the two coordinates in \eqref{eq:PW} may both have positive valuation. Retaining their common valuation in \eqref{eq:pointheight} compensates for the denominator introduced in an integral coordinate.

\begin{lemma}\label{lem:smallplaces}
For each root $W$ one may take zero weight at $2$ and $3$ with
\begin{equation}\label{eq:smallplaces}
 g_w\geq-\frac5{13}\quad(w\mid2),\qquad
 g_w+e_w(W)\geq-\frac{11}{39}\quad(w\mid3).
\end{equation}
\end{lemma}
\begin{proof}
Use an arbitrary derivation as in \eqref{eq:zeroweight}. All equalities between derivatives hold modulo integral elements; in estimates we retain denominators on the left until the valuation of the integral error has been included.

At $2$ write each radicand as $a=2^{2r}a_0$, with $\nu_2(a_0)\in\{0,1\}$. Differentiating $(\sqrt{a_0})^2=a_0$ gives
\[
 \nu(\partial\sqrt{a_0})\geq-1-\nu_2(a_0)/2.
\]
Multiplication by $2^r$ gives the same lower bound for $\partial\sqrt a$. Thus $\nu(\partial\lambda)\geq-3/2$. The two signs in \eqref{eq:sixroots} give
\begin{equation}\label{eq:cuberoots}
 W^3=\begin{cases}\pm i\lambda^p&\epsilon=1,\\\pm\lambda^p&\epsilon=-1.\end{cases}
\end{equation}
Since $\nu(\partial i)\geq-1$ and $3W^2$ is a unit at $2$, we obtain $\nu(\partial W)\geq-3/2$. The transformation \eqref{eq:PW} has unramified entries and unit determinant at $2$. An integral coordinate with unit denominator has the same lower bound. Taking $\ell=3/2$ in \eqref{eq:zeroweight} gives $g_w\geq-5/13$.

At $3$ the field generated by $\sqrt s,\sqrt{s+1},i,\zeta$ has ramification index at most two. Every square root of a unit at an odd prime belongs to an unramified extension, and after an unramified extension a single square root of $3$ suffices for all the radicals. The tame bound in the preceding lemma gives
\[
 \nu(\partial\lambda),\ \nu(\partial\zeta),\ \nu(\partial\zeta^2)\geq-1/2.
\]
Equation \eqref{eq:cuberoots} gives $\nu(\partial W)\geq-3/2$. Put $e=e_w(W)$ and choose the denominator $D_0$ from $A,B'$ with valuation $e$. Divide the other coordinate by $D_0$ to obtain an integral coordinate $x$. Differentiating the defining relation for $x$ gives
\[
 D_0\partial x\equiv J\partial W+E_0\pmod{\OO_{\C_3}},\qquad \nu(E_0)\geq-1/2,
\]
where the terms in $E_0$ come from $\zeta,\zeta^2$. The coefficient of $\partial W$ is
\[
 J=\begin{cases}x-\zeta^2=\rho/A&x=B'/A,\\x\zeta^2-1=-\rho/B'&x=A/B'.\end{cases}
\]
In either chart $\nu(J)=1/2-e$. Including the integral error before division gives
\[
 \nu(\partial x)\geq\min\{-1/2,1/2-e-3/2,0\}-e=-1-2e.
\]
We may therefore take $\ell=1+2e$ in \eqref{eq:zeroweight}. Adding the height correction yields
\[
 g_w+e\geq-\frac5{13}(1+2e)+\frac4{39}+e=-\frac{11}{39}+\frac3{13}e,
\]
as required.
\end{proof}

\paragraph{The index bound.}
\begin{proof}[Proof of Proposition~\ref{thm:index}]
Apply Hypothesis~\ref{hyp:spectral} to each $P_W$ and average over the six roots. With $\kappa=9/52$, Lemmas~\ref{lem:pointheight}, \ref{lem:largeplaces} and \ref{lem:smallplaces} give
\begin{align}
 \kappa\log(y^2)\leq{}&\frac p6L+\frac5{26}\log\frac{s(s+1)}{2d}\notag\\
 &+\frac5{13}\log2+\left(\frac14+\frac{11}{39}\right)\log3-\frac14
 +\frac12\log(1+\lambda^{-2p/3}).\label{eq:mainestimate}
\end{align}
We eliminate $s$ and $y$ using
\[
 \frac{s(s+1)}{2d}=\frac{(\lambda^2-\lambda^{-2})^2}{32d}<\frac{\lambda^4}{32d}
\]
and, from \eqref{eq:lambdaeq},
\[
 y^2=\frac{\lambda^{p-1}}d\frac{1+\epsilon\lambda^{-2p}}{1+\epsilon\lambda^{-2}}
 >\frac{\lambda^{p-1}}{d(1+\lambda^{-2})}.
\]
For $\epsilon=-1$ the middle quotient is greater than one. Substituting these estimates into \eqref{eq:mainestimate} gives
\begin{align}
 \frac{p-147}{156}L+\frac{\log d}{52}<&-\frac14-\frac{15}{26}\log2+\frac{83}{156}\log3\notag\\
 &+\frac9{52}\log(1+\lambda^{-2})+\frac12\log(1+\lambda^{-2p/3}).\label{eq:finalbound}
\end{align}
Here the coefficient of $L$ is $(\kappa-1/6)p-\kappa-10/13$ and that of $\log d$ is $5/26-\kappa$. The positivity of the latter coefficient for $d=p$ uses the saving at $p$ in Lemma~\ref{lem:largeplaces}.

Since $\lambda\geq\sqrt3+\sqrt2>3$ and $2p/3>4$, the right-hand side of \eqref{eq:finalbound} is less than
\[
 -\frac14-\frac{15}{26}\frac{69}{100}+\frac{83}{156}\frac{11}{10}
 +\frac9{52}\frac19+\frac1{162}=-\frac{197}{5265}<0.
\]
We used $\log(1+x)<x$ for $x>0$, $\log2>69/100$ and $\log3<11/10$. For the former logarithmic bound take the first two terms of $\log2=2\sum_{j\geq0}3^{-2j-1}/(2j+1)$; for the latter use $\sum_{j=0}^5(11/10)^j/j!>3$. Since $L>0$ and $d\geq1$, it follows that $p<147$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{cor:allprime}]
For $s\geq2$ combine Propositions~\ref{thm:finite} and~\ref{thm:index}.
For $s=1$, the uniqueness statement in \cite[Lemma~6.12]{TZV} gives
only $F_3(6)=169$ for the first condition, and the second condition
is impossible by Lemma~\ref{lem:pval}.
\end{proof}

\section{Proofs of the main theorems}\label{sec:composite}

\subsection{Reduction of odd indices}
Write $P(k)$ for the largest prime divisor of an integer $k>1$.
The following reduction will be used in the proof of
Theorem~\ref{thm:general-ljunggren} and for the quotient problem in
Section~\ref{sec:applications}.
It requires no further height estimate.

\begin{lemma}\label{lem:factorW}
For positive odd integers $m,n$ put $s_m=sR_m(s)^2$. Then
\begin{align}
 R_{mn}(s)&=R_m(s)R_n(s_m),\label{eq:factorW}\\
 \gcd(R_m(s),R_n(s_m))&=\gcd(R_m(s),n).\label{eq:gcdW}
\end{align}
If $p$ is an odd prime and $q\ne p$ is a prime divisor of $R_p(s)$,
then
\begin{equation}\label{eq:congq}
 q\equiv\pm1\pmod p,\qquad q\geq2p-1>p.
\end{equation}
\end{lemma}
\begin{proof}
By \eqref{eq:lambdaodd}, $\lambda(s)^m=\lambda(s_m)$, so
\eqref{eq:factorW} follows by taking the quotient of the expressions
in \eqref{eq:Rdef}. As a polynomial in $s$, $R_n(s)$ has constant
term $n$. Thus $R_n(s_m)\equiv n\pmod{R_m(s)}$, which proves
\eqref{eq:gcdW}. All odd-index terms are odd by the recurrence at
$X=4s+2$.

Suppose $q\ne p$ divides $R_p(s)$. Choose a root $\tau$ of
$Z^2-(4s+2)Z+1$ over $\F_{q^2}$. It is a nonzero element and
$\tau^q$ is either $\tau$ or $\tau^{-1}$. In this field the
polynomial identity
\[
 R_p(s)=\tau^{-(p-1)/2}(1+\tau+\cdots+\tau^{p-1})
\]
holds by \eqref{eq:FGform}. If $\tau=1$ the right side is $p$,
which is nonzero modulo $q$. Hence $\tau$ has order $p$.
This gives $p\mid q-1$ or $p\mid q+1$. As $p,q$ are odd, the
corresponding positive multiple of $p$ is at least $2p$.
\end{proof}

\begin{lemma}\label{lem:nonsquare}
For every positive integer $s$ and every odd prime $p$, $R_p(s)$ is
not a square.
\end{lemma}
\begin{proof}
This is the square-term theorem of Rotkiewicz~\cite[Theorem~3]{Rotkiewicz}, in the form recalled in
\cite[Theorem R2]{LW}. Indeed, the Lehmer pair is
$(\lambda,\lambda^{-1})$, with parameters $(L,M)=(4s+4,1)$.
They satisfy $(L,M)\equiv(0,1)\pmod4$, $\gcd(L,M)=1$,
$L-4M>0$ and $(L/M)=1$.
\end{proof}

\begin{proposition}\label{prop:maxprime}
Let $k>1$ be odd and $p=P(k)$. If $v_q(R_k(s))$ is even for every
prime $q>p$, then $R_p(s)\in p\Ssq$.
\end{proposition}
\begin{proof}
Write $k=p\ell$. If $q\ne p$ divides $R_p(s)$, then $q>p$ by
\eqref{eq:congq}. In particular $q\nmid\ell$, so
\eqref{eq:factorW} and \eqref{eq:gcdW} give
$v_q(R_k(s))=v_q(R_p(s))$. Hence every prime divisor of $R_p(s)$
other than $p$ has even valuation. By Lemma~\ref{lem:nonsquare},
$R_p(s)$ is not a square, which proves the assertion.
\end{proof}

\paragraph{The indices three and five.}
We have
\begin{equation}\label{eq:3and5}
 R_3(s)=4s+3,\qquad R_5(s)=16s^2+20s+5.
\end{equation}
The relation $R_3(s)=3u^2$ is equivalent to
\begin{equation}\label{eq:R3param}
 s=3j(j+1),\qquad u=2j+1,\quad j\geq1.
\end{equation}
For $R_5(s)=5u^2$, reduction modulo $5$ gives $5\mid s$. Put
$h=1+8s/5$. The equation is equivalent to
$4u^2-5h^2=-1$. The positive solutions of $v^2-5h^2=-1$ are obtained
from the odd powers of $2+\sqrt5$. Write
\begin{equation}\label{eq:R5param}
 v_i+h_i\sqrt5=(2+\sqrt5)^{2i+1},\qquad
 s=\frac{5(h_i-1)}8,\qquad u=\frac{v_i}{2},\quad i\geq1.
\end{equation}
Here $v_i$ is even and $h_i\equiv1\pmod8$, as follows by induction
on multiplying by $9+4\sqrt5$. The excluded power $i=0$ gives $s=0$.
Thus \eqref{eq:R3param} and \eqref{eq:R5param} are the complete
exceptional families at these indices.

\begin{lemma}\label{lem:powers}
Let $p\in\{3,5\}$ and $r\geq2$. Then $R_{p^r}(s)$ has a prime
divisor greater than $p$ of odd multiplicity.
\end{lemma}
\begin{proof}
Suppose otherwise. Define $s_0=s$ and $s_{i+1}=s_iR_p(s_i)^2$.
Then $R_{p^r}(s)=\prod_{i=0}^{r-1}R_p(s_i)$.
For $i<j$, $s_j$ is divisible by $R_p(s_i)^2$ and
$R_p(s_j)\equiv p\pmod{R_p(s_i)}$. Thus different factors have
no common prime divisor other than $p$. By Lemma~\ref{lem:nonsquare}
every factor must be $p$ times a square. In particular
\[
 R_p(s)=pu^2,\qquad R_p(sp^2u^4)=pv^2.
\]
For $p=3$, substitution of $s=3(u^2-1)/4$ in the second relation gives
$v^2=9u^6-9u^4+1$, with $u\geq3$ odd. Put
$N=3u^3-(3u+1)/2\in\Z$. The identities
\[
 v^2-N^2=\tfrac34(u-1)(4u^2+u-1),\qquad
 (N+1)^2-v^2=\tfrac34(u+1)(4u^2-u-1)
\]
place $v^2$ strictly between consecutive squares, a contradiction.

For $p=5$ write $h=1+8s/5$ and $2u+h\sqrt5=(2+\sqrt5)^j$ for an
odd integer $j\geq3$. In this paragraph set
$A_i+B_i\sqrt5=(2+\sqrt5)^i$ for odd $i>0$; thus $h=B_j\geq17$.
The second relation would require
\[
 h'=1+25u^4(h-1)=1+\frac{25}{16}(5h^2-1)^2(h-1)
\]
to be another term of the sequence $B_i$ at an odd index.
For $h\geq17$, elementary estimates give $25h^5<h'<40h^5$.
For example, the lower bound follows from $5h^2-1>(9/2)h^2$
and $h-1\geq(8/9)h$, and the upper bound follows from
$h'<1+(625/16)h^5<40h^5$. The fivefold-angle identity is
\[
 B_{5j}=400h^5-100h^3+5h.
\]
Moreover $B_{i+2}=4A_i+9B_i\geq17B_i$, since $A_i\geq2B_i$.
Therefore
\[
 B_{5j-2}\leq B_{5j}/17<25h^5<h'<40h^5<B_{5j}.
\]
The two indicated terms are consecutive in the increasing sequence of
odd-index terms. This is impossible.
\end{proof}

\paragraph{The mixed index fifteen.}
\begin{lemma}\label{lem:mixed}
If $k=3^r5^t$ with $r,t\geq1$, then $R_k(s)$ has a prime divisor
greater than $5$ of odd multiplicity.
\end{lemma}
\begin{proof}
Suppose otherwise. Proposition~\ref{prop:maxprime} gives $R_5(s)=5u^2$,
so $5\mid s$. Put $X=4s+2$; in particular $X\geq22$.
Directly from the recurrence,
\[
 R_{15}(s)=(X+1)(X^2+X-1)H(X),\qquad
 H(X)=X^4-X^3-4X^2+4X+1.
\]
We have $H(X)\equiv-5\pmod{X+1}$ and $H(X)\equiv3X\pmod{X^2+X-1}$.
Since $H(X)\equiv1\pmod3$ for all $X$ and $H(2)=1$, while
$X\equiv2\pmod5$, it follows that $H(X)$ is coprime to
$15(X+1)(X^2+X-1)$. The factorization \eqref{eq:factorW} with
$m=15$ and \eqref{eq:gcdW} show that every prime divisor of $H(X)$
has the same valuation in $R_k(s)$ as in $H(X)$, since $k/15$
is supported on $3,5$. Thus $H(X)$ would be a square.
But for $N=X^2-X/2-2$,
\[
 N^2-H(X)=\frac{(X-2)(X-6)}4>0,\qquad
 H(X)-(N-1)^2=\frac{7X^2+4X-32}{4}>0.
\]
As $X$ is even, $N$ is an integer. This is again a strict gap between
consecutive squares.
\end{proof}

\begin{proposition}\label{thm:largeodd}
Under the spectral comparison, let $s\geq1$ and let $k>1$ be odd.
Exactly one of the following holds.
\begin{enumerate}
\item $k=3$ and $R_3(s)=3z^2$ for some positive integer $z$.
\item $k=5$ and $R_5(s)=5z^2$ for some positive integer $z$.
\item There is a prime $q>P(k)$ such that $v_q(R_k(s))$ is odd.
\end{enumerate}
The first two alternatives are parametrized by
\eqref{eq:R3param} and~\eqref{eq:R5param}.
\end{proposition}

\begin{proof}
Suppose there is no prime divisor greater than $P(k)$ of odd
multiplicity in $R_k(s)$. Proposition~\ref{prop:maxprime} and
Proposition~\ref{cor:allprime} imply $P(k)\in\{3,5\}$. By
Lemmas~\ref{lem:powers} and \ref{lem:mixed}, only $k=3$ or $5$
remains. Proposition~\ref{prop:maxprime} then gives exactly the first
or second alternative. Conversely, those two alternatives have no
prime divisor greater than $P(k)$ of odd multiplicity. They are
parametrized by \eqref{eq:R3param} and \eqref{eq:R5param}.
\end{proof}

Only the size and parity of the valuation are asserted. The prime need
not be primitive at the full composite index.

\subsection{The equation \texorpdfstring{$ax^4-by^2=1$}{positive-sign quartic}}
\begin{proof}[Proof of Theorem~\ref{thm:positive-quartic}]
If $ab$ is a square the equation has no positive solution,
by the difference-of-squares factorization. Assume otherwise. The
solvability criteria of Le~\cite[Theorem~1]{Le96} for $b>1$ and
Zhu~\cite{Zhu85} for $b=1$ give the claimed necessary and sufficient
condition. Suppose this condition holds and put
$(x_1,y_1)=(\sqrt{U_1},V_1)$ and $t=by_1^2$.
By Lemma~\ref{lem:pellparam} every solution comes from an
odd index $2i+1$ and satisfies
\[
 x^2=x_1^2F_i(4t+2),\qquad y=y_1G_i(4t+2).
\]
In particular $x_1\mid x$, and division by $x_1,y_1$ gives exactly
\eqref{eq:consecutive}, with $X^2=F_i(4t+2)$ and $Y=G_i(4t+2)$.
The indices $i=0,1$ give the normalized solution $(1,1)$ and the
second solution from $4t+1=(2m+1)^2$. If $i>1$,
\cite[Lemma~6.12]{TZV} shows that $i$ is odd and either
$(i,4t+2)=(3,6)$ or $2i+1=p\geq19$ is prime. For $t>1$ the first
case is impossible and the second contradicts
Proposition~\ref{cor:allprime}. Multiplying the normalized solutions
by $x_1,y_1$ proves the formula for $t>1$. If $t=1$, then
$b=y_1=1$ and $ax_1^4=2$, so $a=2$ and $x_1=1$. Ljunggren's
classical classification~\cite{Ljunggren42minus} gives exactly the
two asserted solutions. This also proves the full normalized
classification, including the small parameter.

\end{proof}

\subsection{The equation \texorpdfstring{$x^2-Dy^4=1$}{ordinary positive Pell equation}}
\begin{proof}[Proof of Theorem~\ref{thm:ordinary-pell}]
Write $\varepsilon_D^k=T_k+U_k\sqrt D$.
By \cite[Theorem~1.1]{TVW}, the case of two solutions is already
settled. In the case of a single solution, every index outside the
asserted list is a prime $p\equiv3\pmod4$, $p\geq7$, with $U=pv^2$.
The equality $y^2=U_p=UL_p(2T)$ gives $L_p(2T)\in p\Ssq$.
By \cite[Theorem~2.2]{TZV}, $T$ is odd and $p\geq19$, since the
exceptional term $L_7(6)=239\cdot13^2$ does not have squarefree part $7$.
Put $s=(T-1)/2\geq2$ and $n=(p-1)/2$. Consecutive $L_j(2T)$
are relatively prime and of opposite parity; their sum and difference
are therefore relatively prime. Also $G_n(2T)\equiv p\equiv3\pmod4$.
It follows from $L_p=F_nG_n$ that $F_n(4s+2)$ is a square and
$G_n(4s+2)\in p\Ssq$, contrary to Proposition~\ref{cor:allprime}.
For $D=1785,28560$ the fundamental positive units are
$169+4\sqrt{1785}$ and $169+\sqrt{28560}$, respectively. In the
first case none of $1785j^2+1$ for $j=1,2,3$ is a square, and in the
second the second coordinate is already $1$. In both cases
$U_4=4TU(2T^2-1)=4\cdot13^2\cdot239^2U$ is a square, as is $U$;
\cite[Theorem~1.1]{TVW} excludes further indices.

\end{proof}

\subsection{The equation \texorpdfstring{$x^4+1=Dy^2$}{negative Pell equation}}
\begin{proof}[Proof of Theorem~\ref{thm:negative-pell}]
First suppose that $D$ is squarefree. Write
$\alpha_D=a+b\sqrt D$ and $a=AB^2$ with $A$ squarefree.
Cohn~\cite[Theorems~1--4]{Cohn97} showed that the index of a square
first coordinate must be $A$, that $A$ is odd, and that no prime
factor of $A$ is $3$ or $5$. If $A>1$, every prime $p\mid A$ satisfies
\[
 \frac{\alpha_D^p-\alpha_D^{-p}}{2a}\in p\Ssq.
\]
Since $\alpha_D=a+\sqrt{a^2+1}$, the left side equals $R_p(a^2)$.
This contradicts Proposition~\ref{cor:allprime}. Hence $A=1$.
For a general nonsquare $D$, write $D=dr^2$ with $d$ squarefree. A
solution for $D$ yields a solution $(x,ry)$ for $d$. Its negative
Pell unit is fundamental in $\Z[\sqrt d]$ by the preceding argument
and belongs to $\Z[\sqrt D]$, so it is fundamental in that order as
well. Conversely, a square first coordinate of the fundamental negative
unit supplies a solution.

\end{proof}

\subsection{The equation \texorpdfstring{$Ax^2-By^4=1$}{generalized Pell equation}}
\begin{proof}[Proof of Theorem~\ref{thm:general-ljunggren}]
If $AB$ is a square then, since $A,B$ are coprime, both
are squares, and the difference of two positive squares cannot be $1$.
Otherwise put $s=BV_1^2$. By Lemma~\ref{lem:pellparam}, a solution gives
$y^2=V_k=V_1R_k(s)$ for an odd $k$. If $k>1$ and the third alternative
of Proposition~\ref{thm:largeodd} holds, the prime $q>P(k)$ of odd
valuation in $R_k(s)$ must divide $V_1$. As $s=BV_1^2$ and
$R_k(s)\equiv k\pmod{V_1}$, this forces $q\mid k$, a contradiction.
Thus $k=3$ or $5$ with $R_k(s)\in k\Ssq$, so $\ell=k$.
For $k=1$ we have $\ell=1$. The alternatives are disjoint, and the
Pell parametrization gives the asserted unique solution.
\end{proof}

\section{Further consequences}\label{sec:applications}

The results in this section are consequences of the same prime-index
classification. No new spectral input is used.

\subsection{Explicit solvability tests}
Theorem~\ref{thm:positive-quartic} supplies an explicit test and the
complete list of solutions of the original positive-sign equation,
without first having to solve a new quartic equation in normalized
variables. The corresponding test for the negative sign follows from
the square class of the second Pell coordinate.

More precisely, Theorem~\ref{thm:general-ljunggren} gives the following test. If the generalized Pell equation is not soluble, neither
is the quartic equation. Otherwise, with $s=BV_1^2$ and $V_1=\ell w^2$
as above, it is soluble precisely when
\[
 \ell=1,\qquad\text{or}\qquad
 \ell=3,\ \frac{4s+3}{3}\in\Ssq,\qquad\text{or}\qquad
 \ell=5,\ \frac{16s^2+20s+5}{5}\in\Ssq.
\]
Indeed, these are exactly the conditions for $V_\ell$ to be a square,
by~\eqref{eq:pellcoords} and~\eqref{eq:3and5}.

\subsection{Cohn's quotient problem}\label{sec:cohn}

For a positive integer $a$, set $\alpha=a+\sqrt{a^2+1}$ and define
\begin{equation}\label{eq:Wdef}
 W_k(a)=\frac{\alpha^k-\alpha^{-k}}{2a}=R_k(a^2)
 \quad(k\geq1\text{ odd}).
\end{equation}
These are the quotients of the first coordinates of odd powers of a
negative Pell unit. Cohn~\cite[p.~1351]{Cohn97} conjectured that
$W_k(a)=kz^2$ never occurs for odd $k>1$. At $k=3$, this gives
$4a^2+3=3z^2$, which is soluble. Writing $a=3b$, the relation is
$z^2-12b^2=1$. The positive solutions are
\begin{equation}\label{eq:exceptions}
 a=3b_j,\qquad z=u_j,\qquad
 u_j+b_j\sqrt{12}=(7+2\sqrt{12})^j,\quad j\geq1.
\end{equation}
For instance $a=6$, $z=7$. The general index theorem above implies
that this is the only possible exceptional index apart from $5$.
The following argument excludes $5$ when $s=a^2$.
\begin{lemma}\label{lem:five}
For every positive integer $a$, $W_5(a)\notin5\Ssq$.
\end{lemma}
\begin{proof}
Suppose that
\[
 W_5(a)=16a^4+20a^2+5=5u^2.
\]
Reduction modulo $5$ gives $a=5b$ with $b>0$. Hence
\begin{equation}\label{eq:fivePell}
 4u^2-5(40b^2+1)^2=-1.
\end{equation}
In this proof write $\mathsf F_j$ and $\mathsf L_j$ for the classical Fibonacci and Lucas numbers, respectively. All positive solutions of $x^2-5y^2=-1$ are obtained from odd powers of $2+\sqrt5$. Since $2+\sqrt5=((1+\sqrt5)/2)^3$, equation \eqref{eq:fivePell} yields
\[
 2(40b^2+1)=\mathsf F_{3r},\qquad r\geq1\text{ odd}.
\]
The case $r=1$ gives $b=0$. Otherwise write $r=4m+1$ or $4m-1$ with $m\geq1$. The standard addition identities give
\begin{equation}\label{eq:fibidentity}
 80b^2=\mathsf F_{3r}-\mathsf F_3=\mathsf F_{6m}\mathsf L_{6m\pm3},
\end{equation}
with the corresponding sign. In both cases
\[
 \gcd(\mathsf F_{6m},\mathsf L_{6m\pm3})=4.
\]
Indeed, $\mathsf L_h\mid\mathsf F_{2h}$ and the strong divisibility of Fibonacci numbers give a common divisor of $\mathsf F_6=8$. Here $\mathsf L_{6m\pm3}\equiv4\pmod8$, and $8\mid\mathsf F_{6m}$, giving the equality. Also no Lucas number is divisible by $5$, as follows from the recurrence modulo $5$.

Dividing \eqref{eq:fibidentity} by $16$ now shows that $\mathsf L_{6m\pm3}/4$ is a square, since the two factors after division by $4$ are relatively prime and the Lucas factor is coprime to $5$. By \cite[Theorem 1]{Cohn65}, the only square Lucas numbers at positive indices are $\mathsf L_1=1$ and $\mathsf L_3=4$. Consequently $6m\pm3=3$. The plus sign would give $m=0$, already excluded. The minus sign gives $m=1$ and $80b^2=\mathsf F_6\mathsf L_3=32$, also impossible.
\end{proof}

\begin{corollary}\label{cor:cohnquotient}
Under the spectral comparison, let $k>1$ be odd and $a,z,d$ be positive
integers with $d$ squarefree and with every prime divisor of $d$ at most
$P(k)$. Then
\[
 W_k(a)=dz^2
\]
is possible precisely when $k=d=3$ and $(a,z)$ is given by
\eqref{eq:exceptions}. In particular, \eqref{eq:exceptions} with $k=3$
is the full list of solutions to $W_k(a)=kz^2$.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{thm:largeodd} to $s=a^2$. The alternative $k=5$
is impossible by Lemma~\ref{lem:five}. The remaining case is exactly
\eqref{eq:exceptions}. For the last statement, absorb the square part
of $k$ into the square on the right.
\end{proof}

\subsection{Near-squares in a binary recurrence}
The factorization in \eqref{eq:FG} also gives an immediate consequence
for Conjecture~1.2 of Tzanakis and Voutier~\cite{TZV}.

\begin{corollary}\label{cor:TZV}
Under the spectral comparison, let $a\geq3$, $N\geq5$, and let $c$
be either $1$ or a prime. The equation $L_N(a)=cz^2$ with $z>0$
holds precisely for
\[
 (N,a,c,z)=(6,3,1,12),\qquad (7,6,239,13).
\]
\end{corollary}
\begin{proof}
The square case is already contained in \cite[Proposition~4.7]{TZV}.
For $c$ prime, Theorem~2.2 of \cite{TZV} gives the second listed
exception and otherwise requires $a\equiv2\pmod4$, $N=p\geq19$
prime with $p\equiv3\pmod4$. Write $a=4s+2$ and $n=(p-1)/2$.
The factors $F_n(a)$ and $G_n(a)$ of $L_p(a)$ are coprime and odd,
so one is a square. The congruence $G_n(a)\equiv p\pmod4$ shows
that it is $F_n(a)$ which is a square. This contradicts
Proposition~\ref{cor:allprime}.
\end{proof}

\subsection{An application to a quartic inequality}
The classification of primitive solutions of
\[
 |X^2-cXY^2+Y^4|\leq c+2,\qquad c\geq3,
\]
in \cite[Theorem~1.2]{HPPT} leaves one case dependent on the
consecutive-coefficient conjecture. We record explicitly the contribution
of Theorem~\ref{thm:positive-quartic}, taking account of the small parameter
$t=1$ not covered by that conjecture.

\begin{corollary}\label{cor:inequality}
Under the spectral comparison, for $c\geq3$ with $c\equiv2\pmod4$,
all coprime integer solutions of
\[
 X^2-cXY^2+Y^4=2-c
\]
are given by $(X,|Y|)=(1,1),(c-1,1)$, together with the following
additional solutions:
\begin{enumerate}
\item If $c=n^2+1$ with $n\geq3$ odd, $(X,|Y|)=(1,n)$ or
$(n^4+n^2-1,n)$.
\item If $c=6$, $(X,|Y|)=(29,13)$ or $(985,13)$.
\end{enumerate}
Consequently the remaining case in \cite[Theorem~1.2]{HPPT} is
explicit, with the separate small-parameter exception at $c=6$.
\end{corollary}
\begin{proof}
Write $c=4t+2$ with $t\geq1$. Completing the square gives
\[
 (2X-cY^2)^2=16t\bigl((t+1)Y^4-1\bigr).
\]
We explain the divisibility needed to divide by $(c-2)^2$.
Set $Z_0=|2X-cY^2|/4\in\Z$ and write $t=gh^2$ with $g$ squarefree.
Then $Z_0=ghV$ for an integer $V>0$, and
$(t+1)Y^4-gV^2=1$. The Pell equation $(t+1)U^2-gV^2=1$
has least positive solution $(1,h)$. Lemma~\ref{lem:pellparam}
shows that $h\mid V$. Thus $t\mid Z_0$ and
\[
 (t+1)Y^4-tZ^2=1,\qquad Z=|2X-cY^2|/(c-2).
\]
For $t>1$ apply Theorem~\ref{thm:positive-quartic} with $a=t+1$, $b=t$, $U_1=V_1=1$; its exceptional family
has $c=(2m+1)^2+1$ and $(|Y|,Z)=(2m+1,4m^2+4m+3)$.
If $t=1$, Ljunggren's classical result on $2Y^4-Z^2=1$ gives
$(|Y|,Z)=(1,1),(13,239)$ (see \cite{TZV}, proof of Lemma~5.3).
Substituting in $2X=cY^2\pm(c-2)Z$ gives precisely the pairs in
the statement. They are coprime and satisfy the original equation.
\end{proof}

\section*{Acknowledgments}

The author thanks Professor Preda Mih\u{a}ilescu for his support
and encouragement. The author acknowledges financial support from
the National Natural Science Foundation of China (Grant No.~12101101).

\section*{Declaration of AI assistance}

The author formulated the research problems, developed essential
mathematical ideas, and directed the proofs. OpenAI's ChatGPT assisted
with mathematical exploration, technical arguments, computations,
and manuscript preparation. The author takes full responsibility
for the final results.

\end{document}